\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=23mm,bottom=23mm,headheight=23pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{mathtools,amsthm,amssymb,booktabs,tabularx,array,enumitem}
\usepackage{xcolor,fancyhdr,titlesec,graphicx,pict2e}
\usepackage{hyperref}
\usepackage{microtype}
\definecolor{ink}{HTML}{162E42}
\definecolor{sea}{HTML}{006C69}
\definecolor{muted}{HTML}{446076}
\definecolor{light}{HTML}{E6F3F0}
\definecolor{cinnabar}{HTML}{AD451F}
\hypersetup{colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea,pdfauthor={Viktor Diakin}}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{sea}\leaders\hrule height \headrulewidth\hfill}}
\setlist{leftmargin=1.5em,itemsep=3pt,topsep=2pt,parsep=0pt}
\titleformat{\section}{\sffamily\bfseries\color{ink}\fontsize{19}{22}\selectfont}{\color{sea}\thesection}{.55em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{sea}}{}{0pt}{}
\titlespacing*{\section}{0pt}{0pt}{7pt}
\titlespacing*{\subsection}{0pt}{7pt}{1pt}
\newcommand{\lead}[1]{{\sffamily\bfseries\color{sea}#1}\enspace}
\newcommand{\panel}[1]{\par\begingroup\setlength{\fboxsep}{10pt}\noindent\colorbox{light}{\parbox{\dimexpr\linewidth-2\fboxsep}{\color{ink}#1}}\par\endgroup}
\newcommand{\displaytitle}[1]{{\raggedright\sffamily\bfseries\fontsize{26}{29}\selectfont\color{ink}#1\par}}
\newcommand{\kicker}[1]{{\sffamily\bfseries\small\color{sea}#1\par}}
\newcommand{\thanksline}[1]{{\sffamily\color{muted}#1\par}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\maskfam}{\mathcal H}
\newcommand{\mask}{\mathcal M}
\newcommand{\Prb}{\mathbb P}

\newtheoremstyle{clean}{6pt}{2pt}{\normalfont}{} {\bfseries\sffamily\color{sea}}{.}{.45em}{}
\theoremstyle{clean}
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\argproof}{\textit{Proof.}\enspace}
\renewcommand{\qedsymbol}{\textcolor{sea}{\rule{1.25ex}{1.25ex}}}
\newcommand{\fin}{\hfill\qedsymbol}
\AtBeginDocument{\color{ink}}

\newcommand{\pattern}[2]{\noindent\makebox[94pt][l]{\textbf{#1}}\spacescan#2E\par}
\def\spacescan#1{\ifx#1E\else\ifnum#1=1\colorbox{cinnabar}{\makebox[16pt]{\color{white}\sffamily\bfseries 1}}\else\colorbox{light}{\makebox[16pt]{\color{sea}\sffamily 0}}\fi\kern2pt\expandafter\spacescan\fi}

\def\headertext{HUMAN--AI COLLABORATION \quad / \quad PREPRINT}
\def\footertext{Viktor Diakin \quad \textperiodcentered \quad December 2026}
\hypersetup{pdftitle={Certifying Persistent Human--AI Collaboration under Record Loss, Replacement and Limited Signaling}}
\title{Certifying Persistent Human--AI Collaboration under Record Loss, Replacement and Limited Signaling}
\author{Viktor Diakin}
\date{December 2026}
\renewenvironment{abstract}{\subsection*{Abstract}}{\par}
\begin{document}
\kicker{PARTIAL IDENTIFICATION \quad / \quad NETWORK FLOWS \quad / \quad COMMUNICATION}
\displaytitle{Certifying Persistent Human--AI\\Collaboration under Record Loss,\\Replacement and Limited Signaling}
\thanksline{\textbf{Viktor Diakin} \hspace{1em} Viramelis Laboratory (independent research)}
\begin{abstract}
Can a series of gains over control protocols be attributed to the same human--AI pairs? What would show that both parties have acquired usable information about each other's rules? We study finite repeated tasks under random assignment. A maximum flow gives the sharp minimum prevalence of persistent gains when pairwise failures are local and each arm releases only overlapping tables on a chain.

For $T$ sessions and probes spanning $\ell$ steps, let $L$ be the sharp guarantee from linked records and $L_d$ the guarantee from unlinked length-$d$ windows. For $d>\ell$ we obtain the sharp worst-case envelope
\[
  L_d\ \ge\ \big[1-\lceil (T-\ell)/(d-\ell)\rceil(1-L)\big]_+ .
\]
We also characterize the cost of replacing a partner from a calibrated donor pool. Even for independent original states, rematching by a binary tag can reduce the mean of a score in $[0,1]$ that does not see the tag by up to $5\sqrt{5}-11$.

Finally we derive a sequential random access bound for communicating one fixed, privately requested feature of fresh inputs. This converts the flow certificate into a lower bound on persistent gains with predictive information in both directions. We quantify the costs of committing advice too early and of keeping an encoder fixed at replacement. A finite lookup procedure exhibits compression, reciprocal adjustment, transfer within a task family and positive interaction. Together these observations do not identify a new cognitive mechanism.

\end{abstract}
\subsection*{Two puzzles}
Every check can pass for 90\% of units in two populations with identical four-session tables, yet 80\% pass every check in one population and none in the other. Section 5 shows how five-session tables distinguish them. In Section 15 the same one-bit reply budget gives sharp success rates of $49/64$ or $1$ on four new cards, depending on when the reply is chosen.

\panel{\lead{Reading guide}Sections 1--8 concern evidence under record loss. Sections 9--13 study replacement. Sections 14--19 connect the two to acquisition and testing. All examples are synthetic. The motivating hypothesis of a ``third signal system'' [1] remains open.}

\newpage
\section{Which effect should persist?}
Consider units drawn from a target population. A unit specifies a human, a fixed AI configuration and a task schedule, together with the random inputs in the chosen potential-outcome model. A protocol governs a whole sequence of $T$ sessions. Use parallel assignment before the first session, consistency, positive assignment probabilities, randomization independent of potential histories and no interference across units. Within-unit carryover is part of the treatment.

\subsection*{An example with four protocols}
The intact protocol $F$ allows both directions of correction and access to a longitudinal record. Each comparison protocol changes a specified channel. The following endpoints are measured in all relevant arms before joint discussion of new test items.

\smallskip
\begin{tabularx}{\linewidth}{@{}p{.17\linewidth}X X@{}}
\toprule
\textbf{Arm} & \textbf{Change relative to $F$} & \textbf{Delayed endpoint}\\ \midrule
$H$ & Withhold human corrections from subsequent AI inputs and retrieval. & AI accuracy on new items governed by the corrected rule.\\[3pt]
$A$ & Withhold targeted AI corrections from the participant. & Human accuracy on unaided transfer items.\\[3pt]
$M$ & Withhold the pair's previous record from the AI at session boundaries. & Joint accuracy on new items requiring earlier context.\\
\bottomrule
\end{tabularx}

Write $X_a$ for the complete potential record under protocol $a$, with finite state space and law $P_a$. For each comparison $j$ and checkpoint $t$, predeclare integer scores $f_{jt}(X_F)$ and $g_{jt}(X_j)$ on a common scale and a margin $b_{jt}\ge1$. Define
\begin{equation}
 G=\bigcap_{j,t}\{ f_{jt}(X_F)\ge g_{jt}(X_j)+b_{jt}\},\qquad
 L(P)=\min_{\pi\in\Pi(P)}\pi(G). \tag{1}
\end{equation}
Here $\Pi(P)$ contains all joint laws with the given arm marginals. We use $[c]_+=\max(0,c)$. The minimum exists by finiteness. It is the strongest lower bound justified by those marginals alone. If additional shared baseline variables are recorded, one can solve within each baseline stratum and average. All sharpness claims refer to the stated information model.

\subsection*{Interpreting the target}
For a predeclared prevalence $\rho$, the data force $\pi(G)>\rho$ exactly when $L>\rho$. Zero means that a coupling with no persistent units exists. Other couplings may have many. A stochastic unit includes the chosen realization of task and response noise. A claim about stable individual traits would require additional replication or assumptions.

Using block scores permits occasional errors. The choice of blocks and margins sets the scientific question. Superiority over three interventions can hold for additive effects, so it does not by itself establish a positive interaction contrast.

\newpage
\section{A certificate from complete records}
A linked record connects sessions within an arm. It never needs to connect a participant across mutually exclusive arms. For integer thresholds $z=(z_{jt})$, put
\[
 D(z)=P_F\{f_{jt}\ge z_{jt}\ \forall j,t\}
       -\sum_j P_j\{\exists t:\ g_{jt}>z_{jt}-b_{jt}\}.
\]
\begin{thm}[Simultaneous thresholds]
For (1), $L(P)=\max\{0,\max_z D(z)\}$. It suffices to search the grid of population support values of each $f_{jt}$. A single maximum flow finds the optimum without enumerating the grid.
\end{thm}
\argproof Any unit that passes the intact thresholds and none of the control exceptions is in $G$. The union bound gives the lower certificate.

Build a network from a source to intact records $x$ with capacity $P_F(x)$, and from control records $(j,y)$ to a sink with capacity $P_j(y)$. Add a bridge of capacity $2$ from $x$ to $(j,y)$ whenever some comparison with $j$ fails. A coupling of bad mass $u$ routes $u$ by choosing one failing comparison per bad unit.

Conversely, assign disjoint portions of a unit interval to bridge flows, recording the two endpoints on each portion. For each arm, assigned mass in each cell is at most that cell's probability. Fill its unassigned portions with its residual distribution. This gives all prescribed laws and at least the routed bad mass. Thus the maximum flow equals $1-L$.

A cut of cost at most one crosses no bridge. If $S$ denotes the intact nodes on the source side, every neighboring control node must be there too. Minimizing the cost for that $S$ gives
\[
 L=\max_S\left(P_F(S)-\sum_j P_j(N_j(S))\right).
\]
For nonempty $S$, put $z_{jt}=\min_{x\in S} f_{jt}(x)$. Then $y\in N_j(S)$ exactly when $g_{jt}(y)>z_{jt}-b_{jt}$ for some $t$. Enlarging $S$ to the entire intact threshold set preserves those neighbors. The empty set gives zero. \fin

\subsection*{Why different controls cannot be analyzed in isolation}
Suppose every intact unit scores 2 throughout. Each of three controls scores 2 throughout with probability $1/3$ and otherwise scores 1 throughout. Each separate strict gain holds for $2/3$ of units. The three ties can fall on disjoint thirds, leaving no unit with all gains. If the ties all fall on the same third, $2/3$ qualify. Both worlds have the same complete arm laws.

\panel{\lead{Minimal reporting for a fixed choice}For a frozen $z$, each participant can contribute a single final pass or exception bit. This estimates $D(z)$. Recovering the best adaptive choice of $z$ generally needs richer information.}

\newpage
\section{Overlapping records as a flow network}
Arm $a$ now reports probability tables $\mu_{ai}$ on ordered sets of session indices $B_{ai}$, called bags. Every session belongs to at least one bag. The bags containing any one session form an interval in the order. Neighboring tables agree on their overlap. All length-$d$ windows in time order are an example. No Markov assumption or cross-window linkage is supplied. Every full word over the session alphabets is allowed before imposing the tables.

A rule compares a bag of arm $a$ with a bag of a distinct arm $b$ and specifies forbidden pairs of their values. The event $G$ is that no rule is violated. Let $L_B$ be its minimum probability over all joint laws consistent with all the tables. Join arms by an edge if any rule compares them.

\subsection*{Constructing the network}
For each bag value $u$ of positive mass, make a node with capacity $\mu_{ai}(u)$, implemented by an input-to-output arc. Within an arm connect successive layers whenever the two values agree on the overlap. These links can be factored through a node for each overlap value. All auxiliary arcs have unlimited capacity.

If the arm graph is bipartite, orient comparisons from the left part to the right part, transposing forbidden pairs as needed. Attach the source to the first layer of every left arm. Attach the last layer of each right arm to the sink. For every forbidden pair join the left node's output to the right node's input. Every source-to-sink path uses exactly one such bridge. Denote the maximum flow by $v$.

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(418,67)
\small\sffamily
\put(1,42){\makebox(45,16)[l]{Left}}
\put(1,9){\makebox(45,16)[l]{Right}}
\put(53,42){\makebox(25,16){$s$}}
\put(78,50){\vector(1,0){19}}
\put(98,42){\framebox(58,16){$x_1$}}
\put(156,50){\vector(1,0){21}}
\put(178,42){\framebox(58,16){$x_2$}}
\put(178,9){\framebox(58,16){$y_2$}}
\put(236,17){\vector(1,0){21}}
\put(258,9){\framebox(58,16){$y_3$}}
\put(316,17){\vector(1,0){19}}
\put(335,9){\makebox(25,16){$t$}}
{\color{cinnabar}
\put(207,42){\vector(0,-1){16}}
\put(216,28){\makebox(170,12)[l]{forbidden pair}}
}
\end{picture}

{\footnotesize\sffamily\color{muted}One routed violation in a three-bag chain. The missing left suffix and right prefix are filled later.}
\end{center}
\begin{thm}[Sharp bound for unlinked tables]
In the bipartite case $L_B=[1-v]_+$. If all masses are multiples of $1/N$, an extremal population of $N$ equally weighted units exists. The network size is linear in the number of positive table cells and listed forbidden pairs when overlap nodes are used, counting a cell index as one object.
\end{thm}

\argproof Any compatible population routes its bad mass by selecting one violation per bad unit, retaining the prefix of the left record through the violation and the suffix of the right record starting there. The table masses bound arc loads.

Conversely, take a path decomposition of a flow of value $\min(1,v)$. Give the paths disjoint portions of a unit interval. Each portion fixes a left prefix and a right suffix, made consistent by the interval property. For each arm, prescribed entries in each cell have total mass at most its capacity. We show that the missing portions of the records can be filled simultaneously.

\newpage
\subsection*{Completing a population}
For a left arm, fill its first layer on the unspecified units using residual cell masses. Inductively suppose layer $i$ has the required table. Its values split the units by their overlap with layer $i+1$. Every prespecified value at $i+1$ has a prescribed predecessor, because the prescriptions are prefixes. Within each overlap class, the total unassigned mass equals the remaining demand of the next table by overlap consistency. Partition it to meet that demand. Earlier coordinates cannot conflict because of the interval property. For right arms run the same argument backwards.

Complete arms separately on the same unit interval. All routed portions remain bad. Any additional bad mass beyond the claimed maximum would contradict the routing bound. With scaled integer capacities, an integral flow and all partitions use multiples of $1/N$. \fin

\begin{cor}[Arbitrary comparison graphs]
Make left and right copies of each arm. Right copies run in reverse bag order. Include both orientations of every forbidden pair. For the resulting maximum flow $v_2$,
\[
                 L_B=[1-v_2/2]_+ .
\]
When table masses have denominator $N$, a population of size $2N$ suffices. The factor two can be necessary.
\end{cor}
\argproof Each bad unit now routes its violation twice, once in each orientation. Each copy uses a separate capacity budget. In reverse, take flow of value $\min(2,v_2)$ and halve each path mass. Both endpoints prescribe prefixes in original time order. Their combined usage at any cell is at most half the sum of two identical capacities. Since the endpoints represent distinct arms, no unit receives two prescriptions for one arm. Complete the prefixes as above. Integrality yields the denominator claim. \fin

\subsection*{Two checks on sharpness}
\lead{Three arms.}Each reports one fair bit. Forbid a pair of ones on each edge of a triangle. At most $3/4$ of units can be bad, since each bad unit uses at least two of the expected $3/2$ ones. Equal masses on $000,110,101,011$ attain the bound. The minimum good mass $1/4$ cannot occur on two equally weighted units.

\lead{An informative overlap.}The intact arm gives $000$ and $111$ equal mass, a control is identically zero, and only the two endpoints must beat the control. Singleton tables permit endpoints that never succeed together. The two adjacent-pair tables force all three bits equal, so the exact guarantee rises to $1/2$. Merely adding separate bounds for the endpoints loses this information.

\panel{\lead{Practical boundary}The cost depends on the sizes of the released tables. A dense length-$d$ table over $q$ symbols can have $q^d$ cells. The flow avoids the product of all complete protocol histories.}

\newpage
\section{How much evidence can be lost?}
The flow evaluates a given collection of tables. We next ask for a uniform guarantee when the release format is chosen before the data are collected. There are finitely many protocols on a common time set $[T]$. A failure is a union $\bigcup_{i=1}^m E_i$, $m\ge1$. Each $E_i$ depends only on the records of the arms at a nonempty set $S_i\subseteq[T]$. It may use any number of arms. Unused entries can be ignored.

Let $\mask$ be a family of released time sets. Each arm discloses its exact marginal law on every set $M\in\mask$. Let $L_{\mask}(P)$ be the infimum of $L(Q)$ over arm laws $Q$ agreeing with $P$ on these releases. This infimum is attained. Put
\[
 J(M)=\{i:S_i\subseteq M\},\qquad \maskfam=\{J(M):M\in\mask\}.
\]
Define $R(\maskfam)$ as the smallest $R\ge1$ such that, for all binary vectors $U,V$ with equal laws on each index set in $\maskfam$,
\begin{equation}
             \Pr(V\ne0)\le R\,\Pr(U\ne0). \tag{2}
\end{equation}
The vectors may be defined on separate spaces. If an index is never covered, $R=\infty$. Otherwise $R\le m$ by summing singleton probabilities. This is a union probability problem of the kind studied in approximate inclusion--exclusion [10,11].

\panel{\lead{Example}If each release contains only a single check, $R=m$. One vector fails everywhere with probability $1/m$ and otherwise nowhere. The other always fails at a single uniformly random check. All single-check laws match. If one release contains all checks, $R=1$.}
\begin{thm}[Exact transfer of uncertainty]
If $R=R(\maskfam)<\infty$, then
\begin{equation}
  [1-R(1-L(P))]_+\ \le\ L_{\mask}(P)\ \le\ L(P). \tag{3}
\end{equation}
For each prescribed $p=L(P)\in[0,1]$ the lower envelope is attained over finite alphabets and local tests with the stated footprints. For $R=\infty$ the lower envelope is zero even at $p=1$. Sharpness already holds for an intact protocol and fixed-score comparisons.
\end{thm}

\argproof Write $r(P)=1-L(P)$ for the maximum possible bad mass. Pack nonnegative weights on bad tuples, with their marginal loads bounded by $P_a(x)$ for every arm $a$ and record $x$. Restricting any coupling to bad tuples gives such a packing. Conversely, if its mass is $v<1$, normalize each residual marginal by $1-v$ and add their product law with mass $1-v$. The packing optimum is therefore $r(P)$.

Finite linear programming duality gives a minimum over nonnegative functions $h_a$ on the full record alphabets, with objective $\sum_a\E_{P_a} h_a(X_a)$ and constraints $\sum_a h_a(x_a)\ge1$ on every bad tuple. We may cap each $h_a$ at one.

\newpage
\subsection*{Localization of the dual certificate}
Replace the optimal functions by
\[
 k_a(x)=\max_{1\le i\le m}\ \min_{y:\,y_{S_i}=x_{S_i}} h_a(y).
\]
They can only decrease. For a tuple violating test $i$, select the minimizing completion separately in each arm for that same $i$. The new tuple still violates $i$, so the sum of those minima is at least one. Thus $k$ is feasible and optimal. This step uses unrestricted coupling and local failure events.

At level $s\in[0,1]$, the event $k_a(x)>s$ is a union of $m$ events, the $i$th determined by $x_{S_i}$. Under $P_a$ and any release-compatible $Q_a$ their indicator vectors agree in law on every $J(M)$. Applying (2) and integrating over $s$ gives
\[
 r(Q)\le\sum_a \E_{Q_a} k_a
      \le R\sum_a \E_{P_a} k_a=Rr(P).
\]
Taking the worst $Q$ proves (3). In particular there is no multiplier for the number of intervention arms.

\subsection*{Attaining the envelope}
For finite $R$, normalize the two nonzero parts of the laws in (2) by the larger union mass. Equivalently, choose a law for $V$ supported on nonzero words and minimize $\Pr(U\ne0)$ under the marginal equalities. This compact program attains $1/R$. Indeed, dividing both nonzero parts by $\Pr(V\ne0)>0$ when this is the larger mass and putting any remainder at zero preserves every projected law equality.

For $b=1-p\le1/R$ mix both extremal laws with a common atom at zero, using weight $Rb$ on the extremizers. The resulting union probabilities are $b$ and $Rb$. For $b>1/R$ mix both extremizers with a common nonzero atom until the first union probability is $b$. The second stays one.

Encode each flag $i$ as the parity of $|S_i|$ bits stored at the positions of $S_i$, using a uniform string of the required parity. Use independent random choices for different flags conditional on the vector. For a singleton footprint write the flag directly. A session can carry several bits. A proper subset of a flag's bits is uniform independently of the flag. Thus the raw law on $M$ depends only on the flag law on $J(M)$, and both constructions have identical releases.

Give the intact arm score $1$ for each zero flag and $0$ otherwise, against controls scoring zero, with strict gain required throughout. This realizes the claimed limits. If some footprint is never covered, vary its flag alone, from failure probability $b$ to one. The same parity encoding hides the change. \fin

\newpage
\section{The threshold for delayed probes}
Let $0\le\ell<T$. A check starting at $i$ uses the raw record on $[i,i+\ell]$. There are $m=T-\ell$ starting positions. Several tests on one interval can be grouped into one failure event. All position-specific, length-$d$ window laws are released separately in each arm, without linking windows. Write $L_d$ for the resulting guarantee.

\begin{thm}[Sharp window law]
For $d>\ell$ set $h=d-\ell$ and $K=\lceil m/h\rceil$. For every $p\in[0,1]$,
\[
   \min_{L(P)=p} L_d(P)
   =\begin{cases}
        0,&d\le\ell,\\
        [1-K(1-p)]_+,&d>\ell.
      \end{cases} \tag{4}
\]
The minimum ranges over admissible laws and local checks. Attainment requires only one binary record per session in the varying arm, with a fixed comparison score.
\end{thm}
\argproof For $d>\ell$ each release sees $h$ consecutive flags. Cover all flags by $K$ such intervals, shifting the last one back if needed. The probability of any failure under $V$ is at most the sum of the interval failure probabilities under $U$, bounded by $K\Pr(U\ne0)$. For equality take the spaced set
\[
            I=\{1,1+h,\ldots,1+(K-1)h\}.
\]
Under $U$, all of $I$ fail together with probability $1/K$, otherwise no failures occur. Under $V$ exactly one uniformly chosen member fails. Each $h$-interval sees at most one member, so the released flag laws agree. Apply (3) and its mixtures. When $d\le\ell$ no footprint is covered.

For a binary realization when $\ell>0$, start with $\ell$ independent fair bits independent of the flags $Z$. Set $X_{i+\ell}=X_i\oplus Z_i$ with addition modulo two. A check passes if the two bits agree. Conditional on $Z$, any $\ell$ consecutive bits are independent and fair, since they use distinct initial bits, each flipped by a fixed parity. A longer window is generated from those bits and just the contained flags. Shorter windows are uniform. For $\ell=0$ write $X_i=1-Z_i$. \fin

\lead{Unequal windows.}More generally, if the visible sets of flag indices are intervals covering $[m]$, $R$ is the minimum number of those intervals covering $[m]$. Starting at the first uncovered index, select a containing interval reaching furthest right. Repeat until covered. No available interval contains two selected starting indices, by the furthest-right choice. The same two flag laws on the selected indices match all releases, and the selected cover gives the reverse bound. This argument also allows gaps in the schedule of released windows.

\subsection*{A design rule}
Suppose linked evidence guarantees at least $p$ and one wants a strict guarantee above $\rho$, where $0\le\rho<p<1$. The smallest uniformly sufficient length is
\[
 d_{\min}=\ell+\left\lceil\frac{T-\ell}{k_*}\right\rceil,\qquad
 k_*=\left\lceil\frac{1-\rho}{1-p}\right\rceil-1 .
\]
Indeed $K(1-p)<1-\rho$ exactly when $K\le k_*$. If $p=1$ the minimum is $\ell+1$. If $p\le\rho$ no length suffices uniformly.

\newpage
\subsection*{Twelve sessions with identical short records}
Use $T=12$, $\ell=2$ and ten checks. Take the four initial bit pairs with equal probability, independently of the failure pattern. Compare the intact score with fixed zero scores. All the patterns in this table describe mathematical populations.

\begin{center}
\begin{tabularx}{.97\linewidth}{@{}Xrr@{}}
\toprule
\textbf{Set of failed checks} & \textbf{Population A} & \textbf{Population B}\\ \midrule
None & $8/10$ & $0$\\
All odd indices & $1/10$ & $0$\\
All even indices & $1/10$ & $0$\\
Exactly one specified index, each of ten & $0$ & $1/10$\\ \bottomrule
\end{tabularx}
\end{center}
The following rows illustrate A's two exceptional patterns and one of B's ten possible patterns. A filled dark cell marks a failure.
\begin{center}\small\sffamily
\pattern{A, odd}{1010101010}
\pattern{A, even}{0101010101}
\pattern{B, check 4}{0001000000}
\end{center}

Each individual check passes with probability $9/10$. Each consecutive pair of flags has probabilities $0.8,0.1,0.1,0$ on $00,01,10,11$ in both populations. By the binary construction, all nine indexed four-session laws agree. There are 32 all-pass units among 40 equally weighted units in A, and zero among 40 in B.

Five sessions reveal three successive flags. In A every such triple satisfies $Z_i=Z_{i+2}$. Any compatible full law must obey all these equalities simultaneously, so each parity class is constant. The first pair then determines the entire flag vector. In B, two failures never occur in a triple. The observed B law itself still gives a zero lower bound.

\begin{center}
\begin{tabularx}{.97\linewidth}{@{}Xrrrrr@{}}
\toprule
\textbf{Linked length $d$} & 1--4 & 5 & 6 & 7--11 & 12\\\midrule
Worst guarantee given $L=0.8$ & 0 & .2 & .4 & .6 & .8\\
Guarantee from A's tables & 0 & .8 & .8 & .8 & .8\\
Guarantee from B's tables & 0 & 0 & 0 & 0 & 0\\
\bottomrule
\end{tabularx}
\end{center}

\lead{Two distinct questions}Equation (4) gives the best uniform insurance across laws. The flow gives the most one can certify from the actual tables. Five-session tables in A certify substantially more than the uniform guarantee. For $p=0.8$ and $\rho=0$, the uniform threshold is five. For $\rho=0.2$ it is six because the inequality is strict.

\panel{\lead{What was varied}The length $d$ is the span of linked observations available to an analyst. The lag $\ell$ is the distance between two events in a check. Neither parameter specifies how many messages an AI can remember. A treatment that changes the AI's available history is a separate intervention.}

\newpage
\section{An experiment that could reject the claim}
\subsection*{Separate memory, correction and transfer}
Use generated classification problems with independently randomized conventions. In one family, only the human initially sees a new exception to a rule. In a second family only the AI receives an exception via its private task input. Use a third family in which a later decision requires combining two earlier amendments. Ensure all test items are novel instances. Withhold answers until separate attempts are locked.

Use a frozen model, a controlled external record and an interface that routes each correction through a designated field. Randomize new units to $F,H,A,M$ for the whole study. Match time, token budget, task information outside the designated intervention and opportunities to respond. Replace a withheld message with a matched neutral message. Check logs for leakage through transcripts, other fields and answer keys. Measure the correctness of what was actually sent. Analyze by assignment, including unproductive exchanges.

\lead{Memory specificity.}Add an arm with an equally long, accurate generic rule sheet, or a record from another matched training run on the same rules. This tests whether any relevant context suffices. A comparison with a blank record alone cannot isolate pair-specific learning. A frozen AI can change its behavior through state or retrieval without changing weights.

\lead{Predicting an onset.}For candidate start $s$ let $G_s$ require all registered comparisons from $s$ through a fixed endpoint $T$, and specify a minimum number of remaining checks. For a finite ordered candidate set $\mathcal S$ define
\[
  s_*=\min\{s\in\mathcal S:\ \min_{\pi\in\Pi(P)}\pi(G_s)>\rho\},
       \qquad \min\varnothing=\infty .
\]
This is the earliest suffix the evidence certifies. The bounds are nondecreasing in $s$ because the events are nested. The comparison becomes easier as checks are removed. A claim of acquisition should also compare equal-length early and late blocks and vary available history experimentally.

\lead{Testing irreducibility on a chosen scale.}A factorial extension turns the two correction channels on and off at fixed memory. For a common score require
\[
      Y_{11,t}-Y_{10,t}-Y_{01,t}+Y_{00,t}\ge \gamma>0
\]
alongside transfer. An additive score fails this test. Section 15 gives a table procedure with positive mean interaction and an explicit coupling for a unit-level contrast. The four-arm violation is covered by the uncertainty theorem when local. The pairwise flow does not automatically apply, so use the full joint linear program. Saturation and scale choice matter for this contrast.

\panel{\lead{Prior to recruitment}Specify the target population, task generators, scoring, transfer delays, margins, dropout policy and primary contrasts. Establish consent, appropriate review and data minimization. A single familiar pair can pilot tasks but cannot identify population arm laws.}

\newpage
\section{A direct test of one-way explanations}
The previous bounds concern counterfactual comparisons. A second design puts an observable ceiling on the success of a restricted class of systems. Use $r$ nonoverlapping rounds. At the start of each round the human and the AI receive independent, fresh uniform rule identifiers in $[q]$. They may interact. After a delay, with no further exchange, each must apply the other's rule to a new item. For fixed public item information, its correct answer is a permutation of the relevant identifier. Both must be correct for a joint pass. Let $S$ count joint passes.

\lead{Restricted class.}Before the fresh draws, the system may designate a round as unrestricted, using at most $b<r$ such rounds on any path. Otherwise it selects a constrained direction, possibly using the past. Conditional on the past, the receiving side has side information independent of the target identifier as a whole, plus a signal with at most $c<q$ values. This restriction covers its entire accessible state about that target, including retained messages. Take $1\le c<q$. Public test items are part of the side information. The other direction is unrestricted. In particular $c=1$ allows only one-way transfer.

\begin{prop}[A sharp benchmark for repeated transfer]
For $b<s\le r$, the maximum probability of at least $s$ joint passes under this model is
\[
  Q=\Prb\{\mathrm{Binomial}(r-b,c/q)\ge s-b\}.
\]
For a population mixture with a fraction $\theta$ outside this class fixed before the draws, an observed population rate $u=\Prb(S\ge s)$ forces
$\theta\ge[(u-Q)/(1-Q)]_+$. This is sharp from $u$ alone.
\end{prop}
\argproof Condition on the past and on all independent side information including decoder randomness. The decoder has at most $c$ possible answers, so its success probability is at most $c/q$ by counting [13]. Joint success implies that success. Look only at the first $r-b$ constrained rounds. They exist on every path and selection precedes each fresh draw. Their conditional success probabilities given earlier selected outcomes are bounded by $c/q$ by iterated conditioning. Using successive independent uniforms and the conditional probabilities as thresholds couples these successes below independent Bernoulli$(c/q)$ trials. At most $b$ further successes are possible.

For equality, succeed on $b$ unrestricted rounds. In each remaining round use a fixed list of $c$ guesses, signal the correct one whenever present, and transmit perfectly in the other direction. The mixture bound follows from $u\le(1-\theta)Q+\theta$. Mix the extremizer with perfect transfer for $u>Q$ or deliberate failure for $u\le Q$. \fin

\panel{\lead{Six-round example}With four rules per side, at most two unrestricted rounds and no signal in one direction on the rest, the chance of at least five joint passes is at most $13/256$ (about $5.08\%$). This is a population ceiling. A finite sample requires a separate statistical test.}

Copying stored symbols can exceed this ceiling. Complement it with delayed transfer, context substitution and correction controls. Leaks or routing decisions after the fresh draws invalidate the benchmark.

\newpage
\section{Inference for a fixed decision}
\subsection*{A prospective test with limited retention}
Use an independent pilot to choose $z$ in Theorem 1 or specify it in advance. On a fresh sample, each intact unit reports one bit for meeting all thresholds. Each control unit reports one bit for any exception in its own comparisons. Compute $\widehat D$ as the intact mean minus the sum of the control means. Scores must be computable before deletion of the relevant records. One retained bit does not bound the working memory required to score delayed items.

For independent units in fixed-size arms, Hoeffding's inequality [12] for a weighted sum of independent bounded variables gives, with probability at least $1-\alpha$,
\[
 L(P)\ \ge\ \left[\widehat D-
   \sqrt{\frac{\log(1/\alpha)}{2}\left(\frac1{n_F}+\sum_j\frac1{n_j}\right)}\right]_+ .
\]
The ranges have lengths $1/n_a$ per unit in arm $a$. Dependence between checkpoints of a single unit is unrestricted. A search over $B$ prespecified candidates on the evaluation data can replace $\alpha$ with $\alpha/B$. A trained threshold must be frozen before an independent validation run.

For example, with 100 independent units per arm and hypothetical bit rates $.70,.10,.10,.10$, $\widehat D=.40$ and the one-sided 95\% lower limit is $.1552$. This arithmetic example is neither a power calculation nor a sample recommendation.

\subsection*{Rejecting a proposed prevalence}
Failure to get a positive lower bound leaves open a positive effect. For full arm laws an exact upper endpoint is the maximum total mass packed on \emph{good} tuples subject to the same marginal capacities as in Theorem 4. The residual completion proof is unchanged. For the star in (1), an equivalent smaller program uses a common submass $w(x)\le P_F(x)$. For every $j$ transport that same $w$ to capacities $P_j$ along pairs satisfying all comparisons with $j$. Maximize $\sum_x w(x)$. Given these transports, independently draw the controls conditional on $x$ on the selected mass, then complete the remainder.

One simple finite-sample rejection test uses a single prespecified block difference $\Delta=f-g$, bounded below by $-B_0$, with $G$ implying $\Delta\ge b$. Then
\[
       \Prb(G)\le \min\{1,(\E\Delta+B_0)/(b+B_0)\}.
\]
An upper confidence bound for the difference of the two arm means therefore yields an upper prevalence limit. With scores in $[0,B_0]$, add $B_0\sqrt{\log(1/\alpha)(1/n_F+1/n_j)/2}$ to the empirical difference. An upper limit below $\rho$ rejects prevalence at least $\rho$. Joint reporting of multiple decisions needs simultaneous coverage.

\newpage
\section{What exactly changes in a partner swap?}
Loss of linkage in Sections 3--5 changes what an observer can infer. A handoff can also change the performance being measured. We now connect the two questions through the same persistent-benefit event (1).

Suppose a user and an assistant have developed a way of working together. A successor might receive the visible transcript, a summary, the complete behaviorally relevant state, or a record from another dyad. These interventions answer different questions. Established precedents include conceptual pacts in human communication [14], comparison to pseudo-dyads [15], transfer of behavior between models [16] and bounds on external repair after a handoff [17].

\subsection*{Two controls for an apparent identity effect}
\lead{Exact state.}If the continuation kernel, its full input state, the environment and the law of future randomness conditional on that state agree, changing the instance identifier leaves the continuation law unchanged. Induction on turns proves this by applying the same conditional kernel after each history. A sufficient state includes cues visible to the human. This is a statement about distributions. It does not require the same sampled words.

\lead{Complete public transcript.}Let initially independent private states $U_0,V_0$ include each side's private randomness. Condition on all independent public coins. If the two sides exchange only recorded messages, the likelihood of any fixed transcript $w$ factors as
\[
  \Prb(W=w\mid U_0=u,V_0=v)=a_w(u)b_w(v).
\]
Indeed, group the factors in the chain rule by speaker. Each factor depends on the fixed prefix and that speaker's private state. Bayes' rule preserves independence given $w$. The same holds for any local terminal states computed from the corresponding private state and $w$. This is the classical rectangle property [18]. Resampling one state from its \emph{correct conditional law} then preserves the joint law.

A visible chat log need not include shared observations, hidden routing, off-channel exchanges or retrieved state. Existing common knowledge can make the initial private states dependent. Pasting text into a new instance is not a guarantee of correct conditional sampling.

\panel{\lead{A symmetry trap}Starting from $(u_1,v_1),(u_2,v_2)$, swapping the two humans or swapping the two assistants gives the same unordered set of crossed pairs. A pooled score on those pairs alone cannot identify which side adapted. Retain the identity of the continuing participant and intervene on what each side can carry over.}

\subsection*{A measurable question}
How much of a difference between the intact and rematched populations can survive after retaining a limited record and asking the continuing human a limited number of questions? We first answer for an ideal calibrated replacement. Section 13 gives an experimental design for measuring departures from it.

\newpage
\section{A sharp bound for calibrated replacement}
Let $G_0=(U,V,E)$ be a nonempty finite bipartite graph. An edge $(u,v)$ represents a possible pair of task-relevant human and AI states just before reassignment. The original population has a law $P$ supported on $E$. Crossed outcomes are scored on \emph{all} of $U\times V$, including pairs absent from $E$. A deterministic tag $Z=z(u,v)$ is observed. In cell $z$ with mass $p_z>0$ let $P_z$ be the original conditional law of the pair. Keep the human and draw the replacement state independently from the cell's AI marginal. Define
\[
 D_z(P)=\left\|P_z-P_z^U\otimes P_z^V\right\|_{\rm TV},\qquad
 D(P)=\sum_z p_z D_z(P),\qquad
 \|p-q\|_{\rm TV}=\tfrac12\sum_x |p(x)-q(x)|.
\]
This is a conditional version of a classical dependence coefficient [19]. The same tag remains attached after reassignment. It is not recomputed on the new pair. We assume access to calibrated draws for the actual population. We charge for the tag, not for estimating those distributions.

\begin{lem}[Operational meaning]
$D(P)$ is the largest possible decrease of a common score in $[0,1]$ evaluated on $(z,u,v)$. For any continuation governed by the same kernel in both arms, the sharp lower probability in (1) is at most $D(P)$ if the required gains include a strict gain against this replacement on a common score. A binary test, repeated if necessary, attains $D(P)$ in the two-arm problem.
\end{lem}
\argproof The two tagged laws share mass $\sum_x\min(P_{\rm old}(x),P_{\rm new}(x))=1-D(P)$. Couple this mass identically and generate identical continuations there. Other arm marginals may be appended independently. No strict gain is possible on the identical part. Conversely the indicator of the cells where the old joint mass exceeds the new has a mean difference of $D(P)$. Every coupling of two binary variables has positive-win probability at least their mean difference. Repeat this same indicator at each checkpoint for attainability. \fin

\lead{Interpretation.}This is a ceiling on what the marginal evidence alone can force. It does not bound the fraction of different individual outcomes under every possible joint construction. A particular task may have zero mean loss even when $D(P)>0$.

\begin{thm}[Worst population for a fixed tag]
Let $D_*=\max_z\nu(E_z)$, where $E_z$ is the edge set allowed by that tag and $\nu$ is maximum matching size. Then
\[
 \sup_{P:\,\operatorname{supp}P\subseteq E} D(P)=1-\frac1{D_*}. \tag{5}
\]
The supremum is attained by a distribution on a single cell.
\end{thm}

\newpage
\subsection*{Proof and consequences of the support bound}
\argproof In a nonempty cell with matching number $d$, K\H{o}nig's theorem supplies $d$ vertices covering every edge. Assign each edge to one endpoint in that cover. This partitions the edges into at most $d$ stars, each sharing a common human or AI state. Within each star the conditional pair law factors because one coordinate is constant.

Write the within-cell distribution as $\sum_i w_i A_i\otimes B_i$ for these stars. Its product of marginals contains $\sum_i w_i^2 A_i\otimes B_i$ as a submeasure, and so does the original distribution. Thus their common mass is at least $\sum_i w_i^2\ge 1/d$. Average over cells. For the reverse inequality put equal mass on the $D_*$ edges of a largest cell matching. Rematching preserves membership of that matching with probability $1/D_*$. \fin

\begin{cor}[Archive only]
An encoder that sees the pair and uses at most $k$ tags, fixed before the population law is known, has minimum worst-case distortion
\[
  \min_{z}\sup_P D(P)=1-\frac{1}{\lceil \nu(E)/k\rceil}. \tag{6}
\]
\end{cor}
\argproof Some tag receives at least $\lceil\nu(E)/k\rceil$ edges of a fixed maximum matching. Conversely partition the $\nu(E)$ covering stars as evenly as possible among the tags. A cell cannot contain a matching larger than its number of stars. Apply (5). \fin

\subsection*{If the record is only a proxy for the states}
The encoder in (6) sees both types. A realistic archive may only observe a history $w$. Suppose the two terminal states have product law $A_w\otimes B_w$ given $w$. Form a graph with distinct laws $A_w$ on the left, distinct laws $B_w$ on the right, and an edge for each possible history. The minimum number of tags for zero distortion under \emph{every} reweighting of histories is again its matching number.

For sufficiency group by covering stars. A mixture with a common factor is still a product. For necessity, if one tag merges two histories with both factors different, assign them equal mass. The difference between the mixture and its product of marginals is
\[
  \tfrac14 (A_w-A_{w'})\otimes(B_w-B_{w'}).
\]
Its TV distance is $\tfrac12\|A_w-A_{w'}\|_{\rm TV}\|B_w-B_{w'}\|_{\rm TV}>0$. Therefore every admissible cell is a star. This proves the zero threshold. Formula (5) for positive distortion need not be tight for overlapping noisy laws. With only one sample per history, the laws may also be impossible to estimate reliably.

\newpage
\section{An archive followed by human replies}
Allow a first tag $j=f(u,v)\in[k]$ computed at handoff while both types are accessible. Afterwards only the human state and the tag are available for repair. The human sends $s=g_j(u)\in[r]$. The final cell is $(j,s)$. No answer can use the missing AI state beyond what is available through $(u,j)$. The calibrated replacement is drawn given the final cell.

We optimize deterministic maps uniformly over populations. Publicly known deterministic questions chosen from the past answers and tag are allowed. With at most $t$ replies from a $q$-symbol alphabet, padding short paths gives $r=q^t$ leaves, and any such $g_j$ can be sent in $t$ replies. Questions carry no additional private information.

\begin{thm}[Exact criterion for one-sided repair]
For $d\ge1$, the worst-case distortion can be kept at most $1-1/d$ if and only if there are sets $C_{js}\subseteq V$ of size at most $d$ satisfying
\[
 \sum_{j=1}^k\sum_{s=1}^r |C_{js}|+
 \left|\left\{u:\ \not\exists(s_1,\ldots,s_k)\in[r]^k,\
       N(u)\subseteq\bigcup_{j=1}^k C_{j s_j}\right\}\right|
 \ \le\ krd . \tag{7}
\]
Here $N(u)$ denotes the possible AI partners of $u$.
\end{thm}
\argproof By (5), each cell must admit a vertex cover of size at most $d$. Take $C_{js}$ to be its AI vertices. Any human vertex absent from all the covers must have every neighbor accessible through one selected set per tag, by taking $s_j=g_j(u)$. Every human failing the condition consumes at least one of the remaining cover slots. This gives (7).

Conversely, assign each failing human a distinct free slot in one of the cells, respecting the $d$ slots per cell. Put all edges of that human in its assigned cell, setting the reply for that tag accordingly. For every other human select witnessing replies in (7) and assign each incident edge to any witnessing tag covering its AI endpoint. Fill unused replies arbitrarily. Each cell has the indicated cover, as required. \fin

\lead{No archive.}For $k=1$ the minimum number of replies for zero distortion is the number of human vertices of degree at least two plus the number of distinct AI neighbors of degree-one humans. Each high-degree human needs an exclusive reply since all its edges receive that reply. The remaining humans can be grouped precisely by their single neighbor. Ignore isolated vertices.

\panel{\lead{A restriction with consequences}If a person can read the original record or recall the missing AI type directly, the reply model changes. The cost in (7) is specific to the information that remains accessible.}

\newpage
\subsection*{Complete support and an exact recovery time}
\begin{cor}[Full rectangular support]
For $G_0=K_{a,b}$ with $a$ human and $b$ AI states, the optimal worst-cell matching size and corresponding worst population distortion are
\[
 d_*=\min\left\{\left\lceil\frac{a}{kr}\right\rceil,
                       \left\lceil\frac{b}{k}\right\rceil\right\},
       \qquad D_{\rm opt}=1-\frac1{d_*}. \tag{8}
\]
\end{cor}
\argproof Group human states evenly into $kr$ cells, using the archive to send the first index. Alternatively group AI states into $k$ tags and ignore the reply. Conversely if $b>kd$, no choice of one set per tag in (7) covers all $b$ neighbors of any human. Thus $a\le krd$ is necessary. \fin

For tolerance $0\le\varepsilon<1$ put $m_\varepsilon=\lfloor(1-\varepsilon)^{-1}\rfloor$. With $q\ge2$ response symbols the minimum number of replies is
\[
 t_\varepsilon=
 \begin{cases}
 0,& b\le k m_\varepsilon,\\
 \max\{0,\lceil\log_q(a/(k m_\varepsilon))\rceil\},& b>k m_\varepsilon.
 \end{cases}
\]
This is a required communication budget in the specified model. Elapsed adaptation time must be measured separately.

\subsection*{Eight human strategies, two AI modes}
With no saved bit ($k=1$), zero, one or two binary replies leave a worst-case distortion of $1/2$. Three replies reduce it to zero. A single bit recording the AI mode gives zero without replies. Reversing the continuing side interchanges $a$ and $b$. With no record, one reply then suffices. The two sides can have different recovery costs even though a simple exchange yields identical crossed pairs.

For any particular two-bit reply map, two of the eight human states must give the same answer string. Put equal mass on these two states paired with different AI modes. The original pairing always passes a matching test and an independent replacement passes half the time. This adverse population may depend on the chosen map.

\panel{\lead{Exactly what is restored}Using three reply bits to identify the human type recovers the correct population distribution of AI modes for that type. It need not recreate the original mode of a particular person. Recording the AI mode itself is stronger in this respect.}

If each ideal replacement distribution is approximated to mean TV error at most $\eta$ over cells, the triangle inequality changes the discrepancy by at most $\eta$. This sensitivity bound requires separate evidence for calibration.

\newpage
\section{How the choice of population matters}
Formula (8) fixes the code before choosing the population. For a known population the loss can be smaller and decay gradually. The following example permits an exact comparison on the same state alphabets.

\begin{prop}[A graded binary population]
Let $U$ be uniform on $i=0,\ldots,a-1$ with $a\ge2$ and $\Prb(V=1\mid U=i)=i/(a-1)$. Use no archive and $1\le r\le a$ human replies. Write $a=rm+s$ with $0\le s<r$. The minimum population distortion is
\[
  \frac{(r-s)\lfloor m^2/4\rfloor+s\lfloor(m+1)^2/4\rfloor}{a(a-1)} .
\]
\end{prop}
\argproof For a partition of the row indices into reply groups $B$, the distortion is $\sum_B\sum_{i\in B}|i-\bar i_B|/[a(a-1)]$, since binary TV is the absolute difference of success probabilities. In a group of size $j$ the total distance to its mean is at least the distance to a median. Pairing extremes of distinct integers bounds this from below by $\lfloor j^2/4\rfloor$. Consecutive groups attain that bound. The discrete increments of $\lfloor j^2/4\rfloor$ are nondecreasing. Balancing the group sizes, allowing empty groups initially, minimizes their sum. \fin

\begin{center}
\begin{tabularx}{\linewidth}{@{}Xrrrr@{}}
\toprule
\textbf{Binary replies, no archive} & \textbf{0} & \textbf{1} & \textbf{2} & \textbf{3}\\ \midrule
Worst population, $K_{8,2}$ & $1/2$ & $1/2$ & $1/2$ & $0$\\
Fixed population, $a=8$ & $2/7$ & $1/7$ & $1/14$ & $0$\\
\bottomrule
\end{tabularx}
\end{center}
The fixed population assigns zero mass to two corners of the permitted rectangle. An independent population would already have zero loss without replies. The threshold is a guarantee under uncertainty about the law.

\subsection*{Computational boundary}
\begin{thm}[Deciding exact repair]
For three archive tags and input reply budget $r$, deciding if zero worst-case distortion is achievable is NP-complete, even if every human state has degree at most two.
\end{thm}
\argproof A tag per edge and one reply per human per tag suffice as a polynomial certificate. Check that every occupied cell is a star. Reduce graph 3-colorability [20] for a graph on $n\ge1$ vertices. Use $3n$ AI vertices, one per original vertex and $2n$ additional vertices. Give each AI vertex two private degree-one human neighbors. For every original edge introduce a human adjacent to its two endpoints. Set $r=n$.

\newpage
\subsection*{Why the reduction works}
There are $3n$ cells, each with a one-vertex cover. If $h$ AI vertices are absent from all chosen covers, their $2h$ private humans each need a slot. The other $3n-h$ AI vertices also need slots. Thus $3n+h\le3n$, so every AI vertex has exactly one slot. Two endpoints of an original edge must have different archive tags. Otherwise their common human neighbor would have to give two different replies for the same tag. The tags give a proper coloring.

Conversely, a proper coloring leaves enough room to distribute the additional vertices so each color has exactly $n$ AI vertices. Give these vertices distinct replies within each color. Encode each edge by the color of its AI endpoint. For any one human the endpoint is unique given that color, so the human can provide its reply. Every cell is a star. \fin

\subsection*{An alternative when the archive can randomize}
In the absence of replies, a random public choice of code changes the order of the minimax problem. Write $D_f(P)$ for the loss with tag map $f$. A public seed selects $f$ independently of the already fixed population, is available for calibration and scoring, and is not charged to the tag budget.

\begin{prop}[Public archive design]
For $n=\nu(E)$ and $1\le k\le n$,
\[
   \sup_P\min_f D_f(P)
      =\min_{\mathcal R}\sup_P \E_{f\sim\mathcal R}D_f(P)
      =1-k/n ,
\]
where $f$ ranges over deterministic maps into $[k]$. For $k\ge n$ both values vanish.
\end{prop}
\argproof Give equal mass to an $n$-matching. Each occupied tag with $j$ of those edges contributes $(j-1)/n$, proving the lower bound even for population-specific designs.

Partition the graph into $n$ covering stars of masses $w_i$. Randomly permute the stars uniformly into any fixed $k$ nonempty groups. For each grouping $\mathcal B$ the common mass argument in (5) gives
\[
   1-D_f(P)\ \ge\ \sum_{B\in\mathcal B}
    \frac{\sum_{i\in B}w_i^2}{\sum_{i\in B}w_i},
\]
with zero contribution for zero mass. Each term is convex by the quadratic-over-linear inequality. Its sum averaged over permutations is symmetric and convex. Averaging the mass vector over permutations shows the minimum occurs at equal masses. The right side then equals $k/n$. For every population some deterministic realization is at least as good as the average. \fin

For $n=3$, $k=2$ the deterministic uniform guarantee is $1/2$ in loss, and the public design guarantees $1/3$ in expectation. If the population can change after the seed is revealed, the deterministic bound applies again.

\newpage
\subsection*{How a single bit can imitate a partnership effect}
Can replacement lower a score even if the original states were independent? A tag made from both states can create conditional dependence, a form of collider bias [24]. We now hide the tag from the scorer and the continuation. This removes direct use of the tag from the task. The rematching algorithm still sees it.

\begin{thm}[Sharp null bound for a binary tag]
Let $U,V$ be independent. Generate a binary tag $Z$ by any possibly randomized rule on the pair, with $\Prb(Z=1)=p$. Let $Q=\sum_z p_z P_z^U\otimes P_z^V$ be the rematched pair law. Put $w=\sqrt{\min(p,1-p)}$. Then
\[
  \|P^U\otimes P^V-Q\|_{\rm TV}\ \le\
  \frac{2w^2(1-w)}{1+w}\ \le\ 5\sqrt{5}-11\ \simeq\ 0.180340 . \tag{9}
\]
The first bound is sharp for every $p$. Two states per side suffice. Both bounds apply to any common score in $[0,1]$ depending only on the pair.
\end{thm}
\argproof Constant tags are immediate. Otherwise let $a(u)=\Prb(Z=1\mid U=u)-p$ and $b(v)=\Prb(Z=1\mid V=v)-p$. Expanding both products gives
\[
 Q(u,v)=P^U(u)P^V(v)\left(1+\frac{a(u)b(v)}{p(1-p)}\right).
\]
Write $A=\{a(U)>0\}$, $B=\{b(V)>0\}$, $x=\Prb(A)$, $y=\Prb(B)$ and $t=(x+y)/2$. For $c=\E[a(U)_+]$ and $e=\E[b(V)_+]$ the distance is $2ce/[p(1-p)]$, since both centered terms have mean zero. Independence gives $\Prb(A\cap B)=xy$. Thus
\[
 c+e=\E[Z(\one_A+\one_B)]-2pt
 \ \le\ \min\{2p,\ p+t^2,\ 2t\}-2pt .
\]
Indeed $\one_A+\one_B\le1+\one_{A\cap B}$ and $xy\le t^2$. The right side increases up to $1-\sqrt{1-p}$, is convex until $\sqrt p$, then decreases. Its maximum is the larger of $2(1-p)(1-\sqrt{1-p})$ and $2p(1-\sqrt p)$. This equals $2w^2(1-w)$ by rationalizing each difference. Using $4ce\le(c+e)^2$ gives (9)'s first bound.

Take independent Bernoulli$(w)$ states and mark exactly the pair $(1,1)$, complementing the tag for $p>1/2$. Here $c=e=w^2(1-w)$, and the score $\one_{\{U\ne V\}}$ loses exactly the displayed distance. Differentiating gives the maximum at $w^2+w=1$, hence $w=(\sqrt5-1)/2$ and value $5\sqrt5-11$. \fin

\panel{\lead{Practical control}For fair bits and the same rule, success drops from $1/2$ to $1/3$ without prior coordination. A tag computed from one side alone leaves an independent population unchanged. A comparison arm should therefore vary how the tag is constructed.}

\lead{Near independence.}Let $\beta=\|P-P^U\otimes P^V\|_{\rm TV}$. Under a fixed binary tag rule on the full rectangle and mean calibration error at most $\eta$, any tag-blind mean drop $\Delta$ satisfies
\[
  \Delta\le 5\sqrt5-11+4\beta+\eta .
\]
Indeed the ideal rematching map is $3$-Lipschitz in TV. In a tag cell with marginal submeasures $a,b$ of mass $s$, its output is $a\otimes b/s$. Compared with $a',b'$ of mass $s'$, the $\ell_1$ difference is at most $\|a-a'\|_1+\|b-b'\|_1+|s-s'|$ by first changing $a$, then normalizing $b$ using $s'$ and changing $b$. Empty cells are immediate. Sum over tags and use contraction under marginalization. The original score costs at most another $\beta$. The coefficient four is only an upper bound.

\newpage
\section{Testing a real handoff}
The preceding results describe finite state models. Human strategies and AI modes must be defined and measured independently of the outcomes used for evaluation. An empirical study should allow the model to fail.

\subsection*{What to randomize}
Use the rule-learning task of Section 6 with distinct human instructions and AI response conventions. Start with assigned, observable types and verify that the participants enact them. Keep a separate exploratory analysis for inferred types. Use the same frozen AI configuration across runs. Randomize completed training dyads to one continuation policy per evaluation sequence.

\begin{enumerate}
\item \textbf{Native continuation.} Keep the original pair and the available state.
\item \textbf{State and transcript controls.} Run a fresh instance with all exportable state, and a separate arm with the visible transcript only. Include a sham restart with identical interface cues. Log precisely which components could be transferred.
\item \textbf{Calibrated replacement.} Use a separate donor bank. Draw an AI state independently given the archived tag and reply. For a binary-mode demonstration, compare an exact mode bit with a sham bit and with zero to three binary replies. Include a tag derived from one side alone. Match time budgets and exclude indirect leakage.
\item \textbf{Continuing AI.} Hold the AI state fixed while changing the human donor selection rule and the information available to that donor. Evaluate the AI's own first answer as well as joint outcomes. Swapping names alone cannot separate directions.
\end{enumerate}

\subsection*{What would count as recovery?}
Register a task score in $[0,1]$ for novel items, a practical tolerance $\delta$, a fixed horizon and held-out probes. Use matched task generators and blind scoring. Compare early and late training by randomizing the amount of practice before replacement. A loss present before training may reflect baseline compatibility.

Let $B$ be the number of registered budget-by-checkpoint comparisons. For independent units, a simultaneous two-sided interval for each mean loss uses its empirical value plus or minus
\[
 \sqrt{\tfrac12\log(2B/\alpha)(1/n_F+1/n_j)} .
\]
This follows from Hoeffding and a union bound. Independent assignment units, rather than turns, determine sample sizes. Account for shared donors by design or cluster inference. For two-sided equivalence require the whole interval inside $[-\delta,\delta]$. Define empirical recovery as the first budget for which this holds on all designated subsequent comparisons. Report an unresolved result if none passes.

\panel{\lead{Interpretation}A detectable loss after transcript replay can reflect missing state, decoding or human expectations. Evidence for learned pair specificity also requires an interaction with training and comparison against equally informative alternative records.}

\newpage
\section{What has the pair learned to signal?}
A short message may work because a partner has learned what matters, because the answer was already in a note, or because the test is predictable. We separate these explanations with fresh inputs. This section fixes a meaning space in advance. It tests acquisition of a partner's selection rule within that space. The signs themselves need not have been invented by the pair.

\subsection*{A transfer block}
A receiver needs one coordinate $J\in[n]$ of each of $r\ge1$ independent uniform binary vectors $X_t\in\{0,1\}^n$, called cards. The receiver knows $J$. A sender sees the cards one at a time. On card $t$ the sender transmits one bit. The receiver must commit to an answer for $X_{t,J}$ before the next card. A pass requires all $r$ answers correct. Unlike Section 7, the same coordinate matters throughout the block.

\begin{center}
\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
& Card 1 & Card 2 & Card 3 & Card 4\\\midrule
Position 1 & 0 & 1 & 1 & 0\\
\textcolor{sea}{\textbf{Position 2}} & \textbf{1} & \textbf{1} & \textbf{0} & \textbf{0}\\
Position 3 & 1 & 0 & 0 & 1\\ \bottomrule
\end{tabular}
\end{center}
If $J=2$ and the sender has learned the rule, the messages $1,1,0,0$ suffice. Without any knowledge, the sender still has a useful strategy. It can copy one row throughout. The test must account for such successes.

\lead{Information restriction.}Freeze the training stage before generating cards. Let $H$ contain the sender's complete usable state at that boundary, including any public seed. Conditional on $H$, write $p_i=\Prb(J=i\mid H)$. The entire card stream is independent of all initial states and coins. The sender may remember its own past cards and messages. Any fresh private randomization uses independent coins. The receiver sees its own initial state and the message prefix. No lookahead, return signals, score feedback, timing information or uncharged communication are allowed. The receiver may know extra initial information. With the sender state fixed, its decoding tree for a given $i$ cannot see the fresh cards directly.

\lead{What counts as compression?}If $m$ positions remain possible given a sender state, certain success on the first card requires at least $2^m$ messages. Two distinct assignments to these positions differ on a possible request, so they cannot share a message. Sending the $m$ bits suffices when both sides know the list. With $m=1$ the cost falls to one bit. Training traffic must be reported separately.

\panel{\lead{Baseline}Draw the selector independently of all sender information at the start of training. An increase in its predictability can then be attributed to information acquired after that draw, subject to the isolation rules. Predictability includes external memory.}

\newpage
\subsection*{A sharp sequential bound}
For nonnegative weights $w=(w_1,\ldots,w_n)$ let $F_r(w)$ be the maximum weighted sum of pass probabilities over the possible target positions. The encoder has the same initial state for all targets. The decoder can depend on the target. For $A\subseteq[n]$, $w_A$ sets weights outside $A$ to zero.

\begin{thm}[One fixed request, fresh cards]
With $A$ a uniform random subset of $[n]$,
\[
 F_0(w)=\sum_i w_i,\qquad
 F_r(w)=\E_A\max\{F_{r-1}(w_A), F_{r-1}(w_{A^c})\}. \tag{10}
\]
There exists an optimal decoder that always outputs the received bit. The current optimal sender keeps the side with larger continuation value. In particular $F_r(p)$ is a sharp conditional upper bound for a sender with posterior $p$.
\end{thm}
\argproof Randomized strategies can be bounded by fixing independent random tapes. For a fixed sender state, any extra receiver information conditional on $i$ merely mixes decoding trees for $i$. Use the best such tree separately for each $i$.

Give the sender and receiver the set of still viable targets after each step in an upper bound. This set contains positions on which the transmitted bits have so far produced correct answers. For first bit $b$ let $S_b$ be the set answered correctly by the decoding word for $b$ on the current card. Even granting the full current card to both sides after answering, the continuation contributes at most $\max_b F_{r-1}(w_{S_b})$. The grant is just bookkeeping from the card and the two fixed words. The upper bound allows it when optimizing each continuation.

If the two decoder words agree at $i$, that index survives for both bits or neither with equal probability. Fix the other card entries. Denote the two continuation values without $i$ by $a,b$ and with $i$ by $a',b'$. Nonnegative weights give $a'\ge a,b'\ge b$. Splitting $i$ between messages cannot reduce the expected maximum, since
\[
 \max(a',b)+\max(a,b')\ \ge\ \max(a',b')+\max(a,b).
\]
Repeat until the words are complements. The survivor sets then form a uniform random split. This proves the upper bound. With the echo decoder the sender can compute every surviving set privately and apply the maximizing continuation. The grants are unnecessary. \fin

\lead{Two positions.}Write $\delta=2^{-r}$. If the more likely position has probability $g$, then
\[
                       F_r(p)=\delta+(1-\delta)g . \tag{11}
\]
Copy that position. If the other was wanted, the rows coincide on every card with probability $\delta$. Formula (10) gives the same value by induction. With equal priors the optimal probability of four successes is $17/32$, well above $(3/4)^4$.

\newpage
\subsection*{From unknown states to a training budget}
Write $V_r(m)=F_r(\one_{[m]})$ for the unnormalized uniform objective on $m$ positions, with $V_r(0)=0$. Symmetry and monotonicity in the number of viable positions give
\[
 V_0(m)=m,\qquad V_r(m)=2^{-m}\sum_{a=0}^m \binom{m}{a}
                   V_{r-1}\big(\max\{a,m-a\}\big).
\]
Thus the uniform pass probability is $V_r(m)/m$. After the first card, majority voting is restricted to the surviving rows. Repeating the initial majority vote on every card can be suboptimal.

\begin{cor}[A limit on predictability]
For $g\in[1/n,1]$ set $a=\lfloor 1/g\rfloor$. Form $p^g$ from $a$ entries equal to $g$, the residual $1-ag$ if positive and enough zeros to reach $n$. If $\max_i p_i\le g$, the best possible pass probability is
\[
                         q_r(g)=F_r(p^g). \tag{12}
\]
\end{cor}
\argproof The function $F_r$ is a maximum of linear functions and invariant under permutations. On the probability simplex cut by $p_i\le g$, every vertex has at most one coordinate strictly between zero and $g$, by perturbing two such coordinates in opposite directions. All vertices are permutations of $p^g$, and (10) attains their value. \fin

\begin{thm}[Limited advice before the cards]
For a uniform selector and independent sender inputs, let the incoming training transcript take at most $k$ values for each fixed sender input and tape. The number counts possible complete incoming transcripts, including stopping or timing choices. Outgoing questions can be adaptive. The sharp pass rate is
\[
 C_r(n,k)=\frac1n\max_{\substack{m_1+\dots+m_b=n\\ m_j\ge1}}\sum_{j=1}^b V_r(m_j),\qquad b=\min(k,n). \tag{13}
\]
A predetermined note of the same alphabet size attains this rate when its writer knows the selector.
\end{thm}
\argproof Fix the independent inputs and the coins used to generate the training exchange given the selector. Reveal those independent variables for the upper bound, leaving the selector uniform and the cards undrawn. The incoming transcript partitions the possible selectors. Apply (10) in each cell. Splitting cells cannot hurt. Conversely send the cell of a maximizing partition and use the optimal within-cell strategy. \fin

\panel{\lead{A reversal}For six possible positions and one advice bit, a single card favors groups of sizes $3+3$, giving $3/4$ instead of $71/96$ for $1+5$. Two cards favor $1+5$, giving $297/512$ instead of $9/16$. The remaining split $2+4$ gives $17/24$ and $35/64$. Designing for average accuracy can sacrifice persistent success.}

\newpage
\section{When a question changes the result}
If the relevant request itself depends on private information on both sides, a note prepared before the question can fall short. Consider this controlled training experiment.

\begin{enumerate}
\item The future card sender receives a uniform context $C\in[d]$. The future receiver has a private table of $d$ independent fair bits $B_1,\ldots,B_d$, independent of $C$. The relevant coordinate for all test cards is $J=1+B_C$.
\item The sender can ask one of $\ell$ questions about the table, chosen using $C$ and independent randomness. The receiver sends one reply bit. A sealed note must be chosen without seeing the question or $C$. The context is hidden from the writer until the reply is committed in every arm, apart from what the question reveals. Both arms can send equal-length messages in the same time slots.
\item Freeze the sender's information. Reveal $C$ to the receiver in every arm, with no return path. Draw $r$ fresh two-position cards and run Section 14.
\end{enumerate}

\begin{thm}[Question timing and persistent transfer]
The optimum with $\ell$ question values and one reply bit is
\[
     T_r(d,\ell)=\delta+(1-\delta) C_1(d,\ell),\qquad \delta=2^{-r}. \tag{14}
\]
The optimum for a sealed one-bit note is $T_r(d,1)$. Perfect transfer needs at least $d$ sealed bits or, with one live reply bit, at least $d$ possible questions.
\end{thm}
\argproof By (11) it suffices to maximize the probability of guessing $B_C$ from the context and reply. With fixed coins, the question partitions the contexts. On each cell the reply encodes a uniform bit vector for a reader who knows the desired index. The optimal total number of correct positions in expectation is $V_1(m)$ by (10), even if the encoder uses unrelated entries as randomness. Optimize the partition. Majority on that cell, then copying the inferred position throughout, attains the result. A perfect sealed record must distinguish all $2^d$ tables. With a one-bit response, two different contexts in one cell already need four possible replies for perfect recovery. \fin

\subsection*{Two contexts and four new cards}
\begin{tabularx}{\linewidth}{@{}Xrr@{}}
\toprule
\textbf{Training policy} & \textbf{Best guess of $J$} & \textbf{All four correct}\\ \midrule
No informative reply & $1/2$ & $17/32$\\
Best sealed one-bit note & $3/4$ & $49/64$\\
Context first, then one reply bit & $1$ & $1$\\
\bottomrule
\end{tabularx}

The sharp advantage in optimal pass rates is $15/64$ or $23.4375$ percentage points. A two-bit note removes it. A lookup table attains every entry. This identifies a benefit of timing under a message limit and also specifies a control that should erase it.

\newpage
\subsection*{What these four observations can establish}
Run the two-context protocol in both directions with independent tables. A fixed algorithm stores the selected position from the reply and copies the corresponding bit.

\begin{prop}[Four behavioral properties with a table]
There exists a finite table procedure that changes both parties' messages after training, reduces the zero-error test cost, transfers to independently generated cards and has a positive factorial interaction on the pass-probability scale.
\end{prop}
\argproof Apply (14) in mirrored blocks and average their pass scores. Toggle whether the question is available when the reply is chosen and whether the reply reaches the sender. With the two gates denoted by $a,b$, respectively, use a fair dummy when the reply is blocked. With $a=0,b=1$, send $B_1$ irrespective of context. With $a=b=1$, send $B_C$. For $d=2$, writing $Y_{ab}$ for the mean score,
\[
  Y_{00}=Y_{10}=(1+\delta)/2,\quad
  Y_{01}=(3+\delta)/4,\quad Y_{11}=1.
\]
Thus $Y_{11}-Y_{10}-Y_{01}+Y_{00}=(1-\delta)/4>0$. The zero-error card cost falls from two bits to one. For a single direction couple all arms on the same table, context, dummy and cards. Ignore the dummy and use the same fallback in both blocked arms. Their scores cancel pathwise. The unit interaction equals one exactly when the sealed procedure fails. \fin

In one direction, counting the live question and reply gives $2+r$ bits versus $2r$ for sending both rows without training. Savings begin at $r=3$, excluding the common experimental infrastructure. A full note costs the same two preparation bits as a live exchange. The separate directional budgets matter.

\lead{What a transfer test can miss.}If $B_1=B_2$ a sender can ignore context and perform perfectly on that table. The optimum in (14) averages over the specified random tables. A design that conditions on $B_1\ne B_2$ changes the problem. A single bit then specifies both entries, eliminating the claimed gap.

\subsection*{Sensitivity to a clue about the next question}
In the two-context sealed arm, let the writer see a clue $S$ before committing, with $(S,C)$ independent of the two fair table entries. There are no other channels. Put $s=\E\max_c\Prb(C=c\mid S)$. The sharp block rate becomes
\[
             \delta+(1-\delta)(1+s)/2 .
\]
Grant the reader the clue for an upper bound. Conditional on it, predicting $B_C$ from the one-bit note is a single-card weighted problem with two positions. Apply (11) with one card to get $(1+\max_c\Prb(C=c\mid S))/2$, then apply (11) to the test block. The writer can simply report the entry for the more likely context, and the reader can use it without knowing the clue. This attains the bound.

\panel{\lead{Interpretation for the motivating hypothesis}These properties define a testable form of acquiring a short signal with a shared use. They do not suffice to distinguish a new cognitive mechanism from ordinary storage and rule selection. Even a perfect run can be produced by the table above. A stronger account must predict an observable difference under a further intervention.}

\newpage
\section{Certifying acquisition in the same units}
Let $G$ be the event of persistent gains under (1), augmented to require specified intact-arm audit passes $A_i$. These may include both directions and several delays. Store each entire block's pass as one observed binary endpoint, without further communication during the block. Each new stream must be fresh conditional on its own pre-block state. Require the extra flags by comparison with a constant zero arm. If the other tests are local, Sections 3--5 continue to apply on the resulting session scale.

Write $L_B$ for the sharp minimum of $\Prb(G)$ from the released tables, and $f_i=\Prb_F(A_i^c)$ for each observed failure rate. Let $D_i$ indicate a weak state at audit $i$. For example, take $D_i=\{\max_j\Prb(J_i=j\mid H_i)\le g_i\}$ with $1/n_i\le g_i<1$. Then $\Prb(A_i\cap D_i)\le q_i\Prb(D_i)$ by (12), with $q_i=q_{r_i}(g_i)<1$.

\begin{thm}[A correction to the persistence certificate]
If only the stated tables and the inequalities $\Prb(A_i\cap D_i)\le q_i\Prb(D_i)$ are imposed on the latent labels, the sharp lower probability of $G$ with no weak state is
\[
  \min\Prb\left(G\cap\bigcap_i D_i^c\right)
   =\left[L_B-\sum_i\frac{q_i}{1-q_i}f_i\right]_+ . \tag{15}
\]
For states generated by a specified physical protocol the right side is a valid lower bound.
\end{thm}
\argproof Since $G\subseteq A_i$, its mass carrying label $D_i$ is at most
$q_i\Prb(A_i^c\cap D_i)/(1-q_i)\le q_i f_i/(1-q_i)$. Subtract the union bound. Conversely choose a coupling attaining $L_B$. Assign each label to every failure of its own audit and to disjoint portions of $G$ up to the corresponding allowance, until $G$ or all allowances are exhausted. Split atoms if needed. This preserves the tables and satisfies every inequality. Such labels need not be realizable as actual pre-block information states. \fin

\lead{Worked example.}Suppose two audits fail in $3\%$ and $5\%$ of intact units. A control exception occurs in $22\%$. With only these rates, $L_B=0.70$ for passing both audits and avoiding the exception. For two positions, $g_i=3/4$ and $r_i=4$ give $q_i=49/64$. At least
\[
                    0.70-\frac{49}{15}(0.03+0.05)
                    =\frac{329}{750}\simeq 43.87\%
\]
meet the comparison and have predictability above $3/4$ in both directions. This is population arithmetic. A high conditional guess probability describes information available in a state, regardless of how the participant uses it. In this example the $3/4$ restriction applies to each pre-block state separately. The sealed-note optimum in (14) averages over states, some of which can reveal the rule perfectly.

\newpage
\subsection*{What can be dated?}
For a candidate start $s$ use the same end date and eligible suffixes as in Section 6. Let $I_s$ be the required audits and let $G_s$ include their passes and the registered gains. Define
\[
 B_s=\left[L_{B,s}-\sum_{i\in I_s}\frac{q_i f_i}{1-q_i}\right]_+,
 \qquad s^{\rm cert}=\min\{s:B_s>\rho\}. \tag{16}
\]
For nested suffixes of a common release, $B_s$ is nondecreasing. Before training, a newly assigned independent uniform selector has guess probability $1/n$. When $g_i\ge1/n$, a qualifying state has acquired predictive information since assignment. Formula (16) dates the earliest suffix certifiable by this procedure. The data need not identify the first moment of learning.

\lead{An interval for acquisition.}There is a stronger interpretation when an early checkpoint is guaranteed weak by design. For example, at an early checkpoint the only signal about a uniform four-position request may be its membership in one of two equal groups. Even a perfect record then gives guess probability $1/2$. Suppose a later four-card test uses the same request and establishes a positive mass above $3/4$ by (15). For those qualifying units the change in available information occurred between the two checkpoints. The early restriction must cover every channel, including outcomes of any earlier tests.

\lead{Connection to record loss.}If linked evidence for $G_s$ is at least $p$ and a release has finite multiplier $R$ in Section 4, substitution yields the sufficient bound
\[
    \left[1-R(1-p)-\sum_{i\in I_s} q_i f_i/(1-q_i)\right]_+.
\]
Simultaneous attainability by a physical experiment is left open. Compute the flow on the actual tables whenever possible.

\subsection*{A finite-sample decision}
For a prespecified threshold certificate as in Section 8, write $Z_F$ for the intact threshold pass including all required audits, $Z_j$ for control exceptions and $c_i=q_i/(1-q_i)$. Form the single intact score $W=Z_F-\sum_i c_i\one_{A_i^c}$. For independent units a one-sided lower limit on the qualifying probability is
\[
 \left[\bar W-\sum_j\bar Z_j-
 \sqrt{\frac{\log(M/\alpha)}{2}\left(
   \frac{(1+\sum_i c_i)^2}{n_F}+\sum_j\frac1{n_j}\right)}\right]_+ .
\]
This follows from the range of $W$, Hoeffding [12] and a union bound over $M$ registered choices. It allows arbitrary dependence among audits of one unit. Short tests with $q_i$ near one can make this limit vacuous. Do not insert adaptively optimized sample flows into this formula.

\newpage
\section{What survives a calibrated handoff?}
Return to the rule in Section 10. Let $J$ be the original receiver's uniform request on $[n]$. Reassign the receiver independently within a tag $Z$ of at most $k$ values, so the new request $J'$ is an independent draw from $p_z=\Prb(J=\cdot\mid Z=z)$. The entire donor state is drawn independently of the retained state given $Z$. The same sender, with the same initial state and encoding rule, must work in both conditions. No signal reveals which condition is used. Draw new cards independently. Write $a$ and $b$ for the original and rematched probabilities of passing all $r$ cards.

\begin{thm}[Exact cost of keeping a perfect code fixed]
For $1\le k\le n$, if $a=1$, the maximum possible $b$ is
\[
               b_*=\delta+(1-\delta)\frac{k}{n},\qquad \delta=2^{-r}. \tag{17}
\]
More generally, $b\le b_*+1-a$. If every occupied tag leaves a uniform request on exactly $m\ge2$ positions, then
\[
 b\ \le\ \frac{1+(m-1)\delta}{m}+\frac{m-2}{m}(1-a). \tag{18}
\]
Equality in (18) is possible throughout $0\le 1-a\le 2^{-r(m-1)}$.
\end{thm}
\argproof Couple both tests on the same initial sender and cards, with the same messages. Fix the two initial receivers and all tapes. If $J\ne J'$, the two requested bits on a fresh card are independent and fair. At the current prefix, two messages offer at most two pairs of answers. Both receivers therefore pass the entire block together with probability at most $\delta$ by conditioning in time. If $J=J'$, use one as the bound. Moreover
\[
 \Prb(J=J')=\sum_z\Prb(Z=z)\sum_j p_z(j)^2
 \le\sum_z\max_j \Prb(Z=z,J=j)\le k/n .
\]
The bound on joint success plus $1-a$ bounds $b$. Partition the requests into $k$ nonempty groups, teach $J$ exactly to the sender and always copy its row. With echo decoding this attains (17).

For a uniform cell freeze the sender state, its random tape, the tag and original request $j$. For any position $i$ let $s_i$ be the best success over all decoding trees for this fixed encoding process when the request is $i$. This can grant knowledge of the sender state to the decoder for an upper bound. No decoder has direct access to the cards.

\newpage
\subsection*{Why the slope is sharp}
The simultaneous argument above applies to the two separately optimal decoding trees as well. Hence $s_i+s_j\le1+\delta$ when $i\ne j$. Put $e_*=1-s_j$. The new receiver, independently sampled within the tag, has uniform request even conditional on the original request and frozen sender. Its conditional success is bounded by
\[
  \frac1m\sum_i s_i\le\frac{1-e_*}{m}+\frac{m-1}{m}(\delta+e_*).
\]
The right side is nondecreasing in $e_*$. Since $\E e_*\le1-a$, this proves (18). No equality of the original and new decoding trees is required.

For equality, use the perfect copying strategy except on the following event. The $m$ rows agree on each of the first $r-1$ cards and the true row on the last card is opposite to all the others. This event has probability $2^{-r(m-1)}$. Reverse the last bit there. Original success falls by one on the event, and the number of successful requests increases from one to $m-1$. Randomizing the reversal probability realizes the entire stated interval. \fin

\subsection*{Two different choices at replacement}
An entirely redesigned encoder may instead use the conditional law in the cell. Even with stochastic tags computed from rich training histories, the sharp optimum over such designs and tags is $C_r(n,k)$ of (13). Indeed, conditional independence leaves posterior $p_z$ for the new request. For masses $w_{zj}=\Prb(Z=z,J'=j)$ the optimum is $\sum_z F_r(w_z)$ by homogeneity. This is convex in the matrix with fixed column sums $1/n$. Each column can be assigned entirely to one tag at a maximizing vertex, reducing to (13).

\begin{center}
\begin{tabularx}{\linewidth}{@{}Xrr@{}}
\toprule
\textbf{Six positions, two tags} & \textbf{One card} & \textbf{Two cards}\\\midrule
Keep a perfect code unchanged, best $b$ & $2/3$ & $1/2$\\
Reoptimize for the rematched population & $3/4$ & $297/512$\\
\bottomrule
\end{tabularx}
\end{center}

In the perfect copying construction with deterministic groups, $D(P)=1-k/n$ in Section 10 for states $U=V=J$. For the particular card score, the drop is exactly $(1-2^{-r})D(P)$. Since the original pass is certain, this drop also equals the sharp two-arm lower probability of strict gain in (1). Thus a concrete transfer task approaches the abstract discrepancy as the block length grows.

\panel{\lead{Scope}The $18.034$ percentage point limit in (9) assumes independence before replacement. The copying construction deliberately has a dependent pair of states. It is governed by (17), even for a binary tag.}

\newpage
\section{Why two correct directions need not multiply}
Two independent card streams alone do not justify multiplying the two marginal success rates. Both senders may choose strategies using their own private requests. We analyze a benchmark in which, after conditioning on public training information, those requests are independent and uniform on the same $m$ labels. Each side knows its own request and has no further information about the other's. All random tapes jointly must be independent of the two requests given this public information.

The two testing processes are isolated. The streams are mutually independent and independent of both requests and all tapes. In each direction the encoder may use its own request and that direction's past and current cards. Its decoder sees its own requested index and only that direction's received prefix. No input, message or outcome from the opposite test may enter. One implementation uses two isolated outgoing streams and scores the transmitted bits directly against the requested rows. This implements the echo decoder. In other implementations separation, including private memory, would need justification.

\begin{thm}[Reciprocal success]
For $m\ge2$ let $J_r(m)$ be the largest probability that both directions pass all $r$ cards. With weights of length $m$,
\[
 J_r(m)=\frac{1}{m}
 \left(\max_{w\ge0,\ \|w\|_2=1}F_r(w)\right)^2 . \tag{19}
\]
If $m=2$ or $V_r(m)\le4/3$, then
\[
                  J_r(m)=\frac{1+(m-1)4^{-r}}{m}. \tag{20}
\]
The condition on $V_r$ is sufficient. It holds, in particular, for $2^r\ge3\binom{m}{2}$.
\end{thm}
\argproof Fix tapes. For a single sender without the target, let $v_i$ be the pass probability when position $i$ is requested. The maximum Euclidean norm $M$ of such vectors equals the support maximum in (19) by Cauchy--Schwarz and the choice $w=v/\|v\|_2$. By (10), an echo-decoded strategy attains this maximum.

With requests $i,j$, let $P_{ij}$ and $Q_{ij}$ be the directional pass probabilities. The joint probability conditional on $i,j$ and tapes factors by isolation. Every row of $P$ and column of $Q$ has norm at most $M$. Consequently
\[
        \frac{1}{m^2}\sum_{ij}P_{ij}Q_{ij}\le\frac{M^2}{m}.
\]
Relabel the indices cyclically modulo $m$. In one direction the sender orders rows by $j-i$ using its $i$. In the reverse direction the sender with $j$ orders rows by $j-i$ as $i$ varies. Use the same maximizing strategy. Echo decoding needs no knowledge of the reordering. Both entries equal $v_{j-i}$, attaining the bound.

\newpage
\subsection*{Proof of the long-block formula}
Put $\delta=2^{-r}$. Copying one position gives $v=(1,\delta,\ldots,\delta)$. Every feasible vector has $\sum_i v_i\le V_r(m)$ and $v_i+v_j\le1+\delta$ for distinct $i,j$ by the simultaneous decoding argument for (18). For $m=2$ the latter and $0\le v_i\le1$ give $\|v\|_2^2\le1+\delta^2$ by convexity.

Suppose $V_r(m)\le4/3$. The copying vector shows $(m-1)\delta\le1/3$. If the largest component $t$ is at most $3/4$, then $\sum_i v_i^2\le tV_r(m)\le1$. Otherwise write $z=1-t<1/4$. Every remaining component is at most $z+\delta$. For $z\ge\delta$ their sum is at most $1/3+z$, giving
\[
       \|v\|_2^2\le(1-z)^2+2z(1/3+z)\le1 .
\]
For $z\le\delta$ we have
\[
 \|v\|_2^2\le(1-z)^2+(m-1)(z+\delta)^2
 \le 1+(m-1)\delta^2 ,
\]
since the excess over the last expression is $z[-2+2(m-1)\delta+mz]\le0$. This proves (20).

Finally, under the uniform optimal echo code, all surviving rows agree throughout. The number of survivors is at most one plus the number of row pairs with identical length-$r$ strings, whose expected count is $\binom{m}{2}\delta$. Thus $V_r(m)\le1+\binom{m}{2}\delta$. \fin

\subsection*{A concrete failure of multiplication}
With two possible positions and four cards, copying one's own row in both directions wins jointly whenever the two requests match. If they differ, each stream must have coincident rows. Hence the sharp joint benchmark is
\[
                J_4(2)=257/512\simeq50.20\% .
\]
Multiplying the two separate optima would give $(17/32)^2\simeq28.22\%$. That calculation would treat a feasible strategy with no training as evidence against the untrained model.

\panel{\lead{Short blocks can favor a different strategy}At $m=3,r=1$, copying gives $1/2$ jointly, while majority gives $9/16$. For $m=3,r=4$, copying is optimal with $43/128$. Repetition changes the best strategy as well as the numerical cutoff.}

\newpage
\section{A prospective test of the acquisition claim}
\subsection*{Design and outcomes}
Use a controlled interface with a fixed model, fresh private assignments, clocked slots and a fixed alphabet. Start with two contexts and four cards. Randomize independent dyads to one training policy for the whole evaluation. Use mirrored direction blocks with independent assignments. In each block randomly draw the two-entry table and context. Reserve separate streams for practice. Generate each test card only after freezing the preparation stage and the previous answer. Independent draws may repeat by chance.

\begin{enumerate}
\item \textbf{Live reply.} Show the question before the receiver commits the reply.
\item \textbf{Sealed reply.} Require the one-bit note to be committed before the context is revealed to its writer. Keep the question slot, time and reply length identical. Log commitments and eliminate side channels.
\item \textbf{Blocked reply.} Replace the bit by an independent fair bit. Include both question conditions to estimate the interaction in Section 15.
\item \textbf{Full note.} Deliver both entries without a live exchange. This checks whether the missing information is sufficient. Retain the native and history controls of Section 13 for a distinct test of pair specificity.
\end{enumerate}

\lead{Primary endpoint.}For each direction record all-card success. Compare the live rate to the best sealed rate $49/64$ and compare the randomized arms directly. Exceeding an observed weak baseline alone does not exclude a better note. A lower confidence limit above $49/64$ rejects that restricted note explanation under the assignment and channel assumptions. A low full-note score may signal implementation or capacity limits. Do not expect actual users to reach the mathematical optima.

\lead{Acquisition and transfer.}Separately randomize the number of training opportunities. Keep the assignment stable within a sequence if the objective is retention. In that case do not reuse (14) after earlier replies have leaked information. Use (12) with an audited information set, or refresh the entire assignment for each application of (14). Test novel surface forms by a preregistered relabeling of rows. A result for fresh binary vectors alone establishes within-task transfer only.

\lead{Decision rule.}Register margins, delays, exclusions, missing-data policy and multiplicity. For one block per independent dyad the finite ceiling can be tested using an exact one-sided binomial tail under independent sampling. Use independent units or cluster-aware methods for repeated outcomes. Apply (15) to registered same-unit contrasts. The experiment could establish acquired task information and a causal effect of reply timing. A new neurophysiological signaling system remains outside its identifying power.

\newpage
\section{Prior work and computational checks}
Prior proposals explicitly associate AI with a third signal system [1]. Shi [2], Wu and colleagues [3], and Biempica and colleagues [4] discuss the distinction between performance gains, reciprocal influence, persistence and stronger forms of integration. Empirical work also compares human--AI performance with individual baselines [5]. The one-way benchmark uses elementary guessing and binomial domination arguments.

Sharp bounds on ordinal benefit [6] and multi-marginal transport for causal partial identification [7] establish the background of (1). Bounds from decomposable marginal tables [8] and optimization with overlapping marginals [9] motivate the consistency conditions. The union ratio in (2) belongs to the approximate inclusion--exclusion literature [10,11]. Maximum flow and finite linear programming duality are standard.

\lead{Candidate contribution.}We isolate an explicit flow for local violations across unlinked chains of protocol records, including the doubled construction. We transfer arbitrary within-arm observation masks to a single union-ratio problem with exact attainment and give a binary realization of the resulting delayed-window law. For replacement, the main candidates are the joint budget criterion (7), the exact minimax cost (8), the hardness boundary and the sharp binary-tag bound (9) for an initially independent population. No exhaustive priority claim is made.

\subsection*{Computational checks}
The verification program uses generated inputs. It compares independent formulations to detect implementation or reasoning errors. The mathematical arguments supply the proofs.

\smallskip
\begin{tabularx}{\linewidth}{@{}Xr@{}}
\toprule
\textbf{Comparison} & \textbf{Instances}\\\midrule
All triples of two-unit histograms on two scores in $\{0,1,2\}$, threshold formula versus all permutations of both control arms & 91,125\\[2pt]
Bipartite network versus a full joint linear program & 240\\
Doubled network versus a full joint linear program on triangles & 120\\
Exact paired constructions over horizons 2 through 9 & 816\\
Of these, checks of the network when $d>\ell$ & 576\\\bottomrule
\end{tabularx}

The 360 comparisons with unrestricted linear programs had maximum absolute discrepancy below $10^{-14}$ in the recorded run. Of these, 241 optima were strictly between zero and one. The 12-session example was checked separately using integer counts.

\newpage
\subsection*{Handoff checks and limits of the claim}
The handoff calculations compare a direct search over edge tags and row replies with the independent feasibility test in (7). The direct search optimizes the reply for each tag separately, stopping at the first optimal value when the lower limit one is reached. All checks below use integers or rational arithmetic.

\smallskip
\begin{tabularx}{\linewidth}{@{}Xr@{}}
\toprule
\textbf{Comparison} & \textbf{Instances}\\\midrule
All $3\times3$ tables of nonnegative counts, totals 1--9, tested against the matching bound & 48,619\\
Uniform matchings attaining the support bound on three rows and columns & 33\\
All 511 nonempty labeled supports on three rows and columns, each with $1\le k,r\le3$ & 4,599\\
Mass vectors for the randomized archive on matchings of sizes 2--5 & 5,759\\
All set partitions of $a=2,\ldots,9$ labeled rows, checked for the graded binary example & 26,441\\
Independent $2\times2$ and $3\times3$ populations with binary tags, recomputing the two rematched products in (9) & 81,825\\
Fixed tag frequencies from rational Bernoulli parameters, counting repetitions, equality in (9) & 3,521\\
\bottomrule
\end{tabularx}

The 4,599 optima were 1 in 3,588 cases, 2 in 764 and 3 in 247. The code also checks the final coloring correspondence on 75 labeled graphs after the slots have been forced. For (9), the program checks the radical bounds by squaring integer inequalities.

\subsection*{What is already known}
The handoff experiment draws on prior work on transferred behavior and repair [14--17]. R\"onnb\"ack bounds required external contributions for a prescribed set of constraints and recovery actions. Our cost counts available replies under an explicit human information restriction and a calibrated donor law. The archive is charged for its tag alone. Graph coloring in zero-error coding [21], bipartite matching in channel problems [22] and conditional resampling [23] are established tools. Collider bias is well known [24]. We optimize the induced score change after rematching and removing the tag from view.

\lead{Limits.}The bound is relative to a specified state alphabet, support, accessible information and scoring rule. A transcript may fail to reveal the types. A gap against one chosen replay policy does not bound every possible successor.

\subsection*{Provenance and scope}
Viktor Diakin posed the research question, directed the investigation and selected the scope. The text and mathematical work were primarily AI-generated. The author reports two OpenAI configurations.

\lead{Mira (GPT-6.2, High).}Conceptual discussion, review of earlier drafts and suggestions on how to test the acquisition hypothesis.

\lead{Astra (GPT-6.3, Extra High).}Mathematical formulation, derivations, proofs, literature searches, verification code, computational checks and manuscript preparation. The checks used Python, NumPy and SciPy. No participant data were collected.

\newpage
\subsection*{Relation to convention formation and random access codes}
Repeated reference games already measure how partners shorten messages and adapt their descriptions [25--27]. Those experiments motivate the communication budget. Our cards replace free language with explicit, randomly assigned requests. This sacrifices ecological realism to make the competing explanations quantitatively testable.

The $r=1$ case of (10) is the classical majority code [28] and, with nonuniform requests, weighted majority [29]. Sending an index before a response is a standard way to reduce the communication cost of INDEX [30]. These ideas and the elementary two-position calculation are background, not independent priority claims. Reciprocal guessing has also been studied in games with different communication rules [31].

The specific candidates for further comparison are the sequential formula (10) for a persistent request without feedback, its use with (15) and (17)--(18), and the reciprocal norm formula (19) with the regime (20). The bound in (15) is sharp for a relaxation. The realization by an actual pair may satisfy additional restrictions. No claim of an exhaustive priority search is made.

\subsection*{Checks for Sections 14--19}
\begin{tabularx}{\linewidth}{@{}Xr@{}}
\toprule
\textbf{Comparison} & \textbf{Cases}\\\midrule
All current pairs of decoder words, including constants, against (10) for sorted positive integer weights up to four, $n\le4$, $1\le r\le5$ & 345\\
Concentration check for (12) with integer weights & 1,365\\
Labeled training maps on up to seven positions, each checked at five horizons against (13) & 3,526\\
All possible one-bit notes on full tables of one through four contexts & 65,812\\
Explicit original and rematched scores on streams for (18), counting both strategies & 10,072\\
Window flows with two latent constraints against full linear programs & 420\\
\bottomrule
\end{tabularx}

The linear programs enumerate the hidden flags and complete binary histories consistent with released windows. There were 278 positive interior bounds. All discrepancies were below $10^{-10}$. For (19), enumerating the choices for complementary card pairs at $m=3,r=4$ yielded 77,359 distinct candidate vectors, with maximum joint rate $43/128$. This count includes nonextreme vectors. No human or model trial is represented by these counts.

\panel{\lead{What would distinguish stronger accounts?}The operational claim concerns access to a partner's assigned rule. To argue for a further mechanism, specify an intervention under which a conventional code and the stronger account make different predictions. A score compatible with both does not select between them.}

\newpage

{\small\raggedright

\smallskip
\thanksline{Titles link to the cited works. All numerical examples use synthetic data.}
}

\begin{thebibliography}{99}
\setlength{\itemsep}{5pt}
\bibitem{ref1} M. I. Kamalova (2025). \href{https://www.tadqiqot.uz/index.php/neurology/article/view/13056}{Formation of the third signal system: Adaptive mechanisms of the brain in interaction with artificial intelligence}. Zhurnal nevrologii i neirokhirurgicheskikh issledovanii, 6(6/2). In Russian, title translated. Cited for earlier use of the term.
\bibitem{ref2} E. R. Shi (2026). \href{https://doi.org/10.3389/fpsyg.2026.1768785}{From evolutionary individuality to cognitive integration: a cross-modular perspective on human--AI coevolution}. Frontiers in Psychology 17, 1768785.
\bibitem{ref3} X.-K. Wu, M. Chen and G. Fortino (2026). \href{https://doi.org/10.3390/bdcc10080261}{Cognitive Entanglement: Toward a Developmental Framework of the Human-AI Coevolutionary Leap}. Big Data and Cognitive Computing 10(8), 261.
\bibitem{ref4} E. Biempica, E. Bruner and J. F. Poyatos (2026). \href{https://arxiv.org/abs/2611.24149}{Human-LLM Cognitive Extension: A Framework for Studying Coupled Cognition}. Preprint, arXiv:2611.24149.
\bibitem{ref5} M. Vaccaro, A. Almaatouq and T. Malone (2024). \href{https://doi.org/10.1038/s41562-024-02024-1}{When combinations of humans and AI are useful: A systematic review and meta-analysis}. Nature Human Behaviour 8, 2293--2303.
\bibitem{ref6} J. Lu, P. Ding and T. Dasgupta (2018). \href{https://doi.org/10.3102/1076998618776435}{Treatment Effects on Ordinal Outcomes: Causal Estimands and Sharp Bounds}. Journal of Educational and Behavioral Statistics 43(5).
\bibitem{ref7} Z. Gao, S. Ge and J. Qian (2025). \href{https://proceedings.mlr.press/v258/gao25b.html}{Bridging Multiple Worlds: Multi-marginal Optimal Transport for Causal Partial-identification Problem}. Proceedings of Machine Learning Research 258, 721--729.
\bibitem{ref8} A. Dobra and S. E. Fienberg (2000). \href{https://doi.org/10.1073/pnas.97.22.11885}{Bounds for cell entries in contingency tables given marginal totals and decomposable graphs}. PNAS 97(22), 11885--11892.
\bibitem{ref9} X. V. Doan, X. Li and K. Natarajan (2015). \href{https://doi.org/10.1287/opre.2015.1424}{Robustness to Dependency in Portfolio Optimization Using Overlapping Marginals}. Operations Research 63(6), 1468--1488.
\bibitem{ref10} N. Linial and N. Nisan (1990). \href{https://research.ibm.com/publications/approximate-inclusion-exclusion--1}{Approximate Inclusion-Exclusion}. Proceedings of the 22nd ACM Symposium on Theory of Computing.
\bibitem{ref11} J. Kahn, N. Linial and A. Samorodnitsky (1996). \href{https://doi.org/10.1007/BF01271266}{Inclusion-Exclusion: Exact and Approximate}. Combinatorica 16.
\bibitem{ref12} W. Hoeffding (1963). \href{https://doi.org/10.1080/01621459.1963.10500830}{Probability Inequalities for Sums of Bounded Random Variables}. Journal of the American Statistical Association 58, 13--30.
\bibitem{ref13} G. Smith (2009). \href{https://cs.au.dk/~askarov/lbs-course/2017/reading/fossacs09.pdf}{On the Foundations of Quantitative Information Flow}. FoSSaCS, 288--302. Background on single-guess success.
\newpage
\par\smallskip\noindent{\large\sffamily\bfseries\color{sea}Partner specificity, handoff and mathematical background}
\bibitem{ref14} S. E. Brennan and H. H. Clark (1996). \href{https://pubmed.ncbi.nlm.nih.gov/8921603/}{Conceptual pacts and lexical choice in conversation}. Journal of Experimental Psychology: Learning, Memory, and Cognition 22(6), 1482--1493.
\bibitem{ref15} P.-Y. A. Wang, C. Mishra, A. \"Ozy\"urek, P. Rubio-Fern\'andez and E. Ghaleb (2026). \href{https://doi.org/10.18653/2026.emnlp-main.1978}{Aligned but Not Partner-Specific: How Multimodal LLM Agents Succeed in Reference Games Without Forming Conceptual Pacts}. EMNLP 2026, 45006--45023.
\bibitem{ref16} Y. Choi, S. Hwang, S. Jun, S. Lee, S. Choi, M. Park and D. Kim (2026). \href{https://arxiv.org/abs/2610.19712}{New Model, Old Habits: Behavior Transfer under Model Swapping in Multi-Session LLM Agents}. Preprint, arXiv:2610.19712.
\bibitem{ref17} L. R\"onnb\"ack (2026). \href{https://doi.org/10.1007/s44564-026-00035-w}{Bounds on user repair after context loss in AI handoffs}. Discover Informatics 1, 32.
\bibitem{ref18} M. Sudan, H. Tyagi and S. Watanabe (2020). \href{https://doi.org/10.1109/TIT.2019.2946364}{Communication for Generating Correlation: A Unifying Survey}. IEEE Transactions on Information Theory 66(1). See the section on communication protocols and the rectangle property.
\bibitem{ref19} M. E. Ahsen and M. Vidyasagar (2013). \href{https://doi.org/10.1109/ASCC.2013.6606096}{On the computation of mixing coefficients between discrete-valued random variables}. Asian Control Conference.
\bibitem{ref20} M. R. Garey, D. S. Johnson and L. Stockmeyer (1976). \href{https://doi.org/10.1016/0304-3975(76)90059-1}{Some simplified NP-complete graph problems}. Theoretical Computer Science 1(3), 237--267.
\bibitem{ref21} P. Koulgi, E. Tuncel, S. L. Regunathan and K. Rose (2003). \href{https://scl.ece.ucsb.edu/sites/default/files/publications/d03_3_0.pdf}{On zero-error source coding with decoder side information}. IEEE Transactions on Information Theory 49(1).
\bibitem{ref22} R. Ahlswede and N. Cai (1998). \href{https://www.math.uni-bielefeld.de/ahlswede/homepage/public/133.pdf}{Information and Control: Matching Channels}. IEEE Transactions on Information Theory 44(2), 542--563.
\bibitem{ref23} T. B. Berrett, Y. Wang, R. F. Barber and R. J. Samworth (2020). \href{https://academic.oup.com/jrsssb/article/82/1/175/7056014}{The Conditional Permutation Test for Independence While Controlling for Confounders}. Journal of the Royal Statistical Society Series B 82(1), 175--197.
\bibitem{ref24} T. Q. Nguyen, A. Dafoe and E. L. Ogburn (2019). \href{https://doi.org/10.1515/em-2017-0013}{The Magnitude and Direction of Collider Bias for Binary Variables}. Epidemiologic Methods 8(1), 20170013.

\par\smallskip\noindent{\large\sffamily\bfseries\color{sea}Convention formation and communication}
\bibitem{ref25} R. Hawkins, M. Kwon, D. Sadigh and N. Goodman (2020). \href{https://doi.org/10.18653/v1/2020.conll-1.33}{Continual Adaptation for Efficient Machine Communication}. CoNLL, 408--419.
\bibitem{ref26} S. Vaduguru, Y. Hua, Y. Artzi and D. Fried (2026). \href{https://doi.org/10.18653/v1/2026.acl-long.1946}{Success and Cost Elicit Convention Formation for Efficient Communication}. ACL, 42033--42050.
\bibitem{ref27} P. Zeng et al. (2026). \href{https://doi.org/10.18653/v1/2026.acl-long.410}{LVLMs and Humans Ground Differently in Referential Communication}. ACL, 9061--9087.
\bibitem{ref28} A. Ambainis, D. Kravchenko, S. Sazim, J. Bae and A. Rai. \href{https://arxiv.org/abs/1510.03045}{Quantum Advantages in $(n,d)\mapsto1$ Random Access Codes}. arXiv:1510.03045. See the classical encoding result.
\bibitem{ref29} G. P. Alves, N. Gigena and J. Kaniewski (2023). \href{https://arxiv.org/abs/2302.08494}{Biased Random Access Codes}. arXiv:2302.08494.
\bibitem{ref30} T. Roughgarden (2015). \href{https://www.timroughgarden.algorithmsilluminated.org/w15/l/l2.pdf}{Lower Bounds for One-Way Communication: Disjointness, Index, and Gap-Hamming}. CS369E, Lecture 2, Stanford.
\bibitem{ref31} M. L. Almeida et al. (2010). \href{https://doi.org/10.1103/PhysRevLett.104.230404}{Guess Your Neighbor's Input: A Multipartite Nonlocal Game with No Quantum Advantage}. Physical Review Letters 104, 230404.
\end{thebibliography}
\end{document}